\documentclass[11pt,reqno]{amsart}

\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb}
\usepackage[a4paper,textwidth=147mm,textheight=232mm,centering]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[hyphens]{url}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Circular Colourings Below Three in Quadratic Spaces},
  pdfauthor={Hugo Sun},
  pdfsubject={Combinatorics and number theory},
  pdfkeywords={Circular chromatic number, quadratic form, unit-distance graph, valuation, winding number}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\chi_{\mathrm c}}
\newcommand{\id}{\mathrm I}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\chr}{\operatorname{char}}
\newcommand{\sg}{\{\pm1\}}
\newcommand{\ang}[1]{\langle #1\rangle}
\title[Circular colourings below three]{Circular Colourings Below Three\\ in Quadratic Spaces}
\author[Hugo Sun]{Hugo Sun\\\NoCaseChange{\textit{Independent researcher}}}
\thanks{Email: \href{mailto:maths@hugosun.com}{\texttt{maths@hugosun.com}}\qquad
ORCID: \href{https://orcid.org/0009-0003-6242-4474}{\texttt{0009-0003-6242-4474}}}
\date{}
\DeclareMicrotypeSet[expansion]{body}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{body}
\begin{document}
\begin{abstract}
Join two vectors when the quadratic form of their difference equals
one. As the field and quadratic space vary, the circular chromatic
numbers strictly between two and three are exactly $2p/(p-1)$ for
primes $p\ge5$. In particular the interval $(5/2,3)$ is empty.
Positive binary forms over the rationals realize every value.
For a nonbipartite graph in characteristic different from two, a
colouring below three exists precisely when the unit Gram matrix
admits a rank-one reduction at such a prime, with one exception
over the field of five elements. The largest admissible prime
determines the optimum. In characteristic two a nonbipartite
example has circular chromatic number at least four.
We give an equivalent valuation criterion and classify every optimal
colouring below three on each component up to circle isometry.
The key step for nonbipartite graphs is an integral decomposition
of the winding in terms of signed step sums divided by residue primes.
We also obtain finite induced witnesses for the circular chromatic
number truncated at three and finite arithmetic tests over number fields.
\end{abstract}
\maketitle
\section{The gap and the inverse problem}

The unit-distance graph of the rational plane with squared
distance $x^2+y^2$ is bipartite. Change the coefficient of $y^2$
to $3$, $7$ or $15$. All three graphs now have chromatic number
three, but their circular chromatic numbers are $3$, $7/3$ and
$5/2$, respectively. For the last two examples a colouring is
obtained by reducing the first coordinate of a unit step modulo
$7$ or $5$. We prove that an arithmetic construction of this kind
accounts for \emph{every} optimal colouring strictly between two
and three, apart from one explicit exception.

Let $q$ be a quadratic form on a vector space $V$ over a field $K$.
There is no assumption on the dimension, the radical or the field.
Set
\[
 U=\{u\in V:q(u)=1\},\qquad A=\ang{U}_{\Z}.
\]
In the graph $G(q)$ on $V$, vertices $x,y$ are adjacent if
$x-y\in U$. We assume $U\ne\varnothing$, thus excluding edgeless
graphs. The components are the translates of the additive group $A$.

Write $\T=\R/\Z$ with its usual distance, so the circumference
is one. A circular $r$-colouring of a graph $G$ is a map of its
vertices into $\T$ taking adjacent vertices to points at distance
at least $1/r$. Its circular chromatic number $\cc(G)$ is the
infimum of such $r\ge2$, with value $\infty$ if there are none.
If finite, the infimum is attained by compactness of the product
of the vertex circles. At an integer $r$, ordinary $r$-colourability
is equivalent to circular $r$-colourability, by using equally spaced
points in one direction and partitioning into half-open arcs in the
other. We abbreviate $\cc(G(q))$ to $\cc(q)$. The maps need satisfy
no regularity assumption.

\subsection{Rank-one reductions}
Call an element of $U$ a unit or a step and fix $e\in U$.
For $\chr K\ne2$, let $B$ be the unique symmetric bilinear form
with~$B(x,x)=q(x)$. Write~$u\perp v$ for $B(u,v)=0$
and put
\[
 S=\Z[1/2,B(u,v):u,v\in U]\subseteq K.
\]
A \emph{reduction at $p$} is a unital homomorphism $\rho:S\to\F_p$
for an odd prime $p$, satisfying
\begin{equation}\label{gram}
 \rho B(u,v)=\rho B(u,e)\,\rho B(v,e)\qquad(u,v\in U).
\end{equation}
Equivalently the reduced Gram matrix has rank one. The diagonal
is all ones, so $\eps(u)=\rho B(u,e)$ takes values in $\sg$,
which we read as ordinary integers. Changing $e$ changes at most
the overall sign and leaves the condition unchanged. The signs
determine $\rho$ at fixed $p$ since they determine its values on
the generators. By additivity $B(x,e)\in S$ for $x\in A$. The map
$x\mapsto\rho B(x,e)$ on $A$ takes edges to edges of the cycle
on $\Z/p\Z$ with steps $\pm1$.

\begin{thm}[Classification and rigidity]\label{main}
Suppose $G(q)$ is nonbipartite. In characteristic two,
$\cc(q)\ge4$. In the remaining characteristics, unless the quotient
by the radical of $B$ is isometric to the split plane $xy$ over
$\F_5$, the following are equivalent.
\begin{enumerate}
\item $\cc(q)<3$.
\item There is a reduction at a prime $p\ge5$.
\item There is a valuation ring $\OO$ of $K$ of residue characteristic
$p\ge5$ such that $q(e^\perp)\cap\OO^\times=\varnothing$.
\end{enumerate}
The primes in the last two conditions coincide. When they exist,
let $p$ be the largest. Then
\[
 \cc(q)=\frac{2p}{p-1}.
\]
On $A$, up to a rotation and possibly a reversal of the target
circle, the optimal colourings are precisely
\begin{equation}\label{optimal}
 x\longmapsto\frac{p-1}{2p}\,\rho B(x,e)\pmod1
\end{equation}
for the reductions at this $p$, interpreting residues by integer
lifts. Distinct reductions give inequivalent maps.

In the exceptional case $\cc(q)=5/2$. Use the basis $(1,1),(2,3)$
of the quotient. In \eqref{optimal} take $p=5$ and replace
$\rho B(-,e)$ by either of the two linear functionals taking
values $1,\pm1$ on this basis, pulled back to $A$. These give
precisely the two optimal colourings up to circle isometry.
\end{thm}

The maximum, when the prime set is nonempty, exists because the sign sum on an odd
closed walk is odd and divisible by the prime of any reduction.
Thus every such prime is bounded by the length of that walk.
A graph is bipartite precisely when it has no odd closed walk.
In that case $\cc(q)=2$, with the two antipodal colours forced on
each component. In all cases the colouring on $A$ can be copied to
each translate of $A$, and the choices on different components are
independent.

\begin{cor}[Spectrum]\label{gap}
The set of possible values below three is
\[
 \{2\}\ \cup\ \{2p/(p-1):p\ge5\text{ prime}\}.
\]
In particular no value lies in $(5/2,3)$. Positive binary forms
over $\Q$ realize this whole set and the endpoint three.
\end{cor}

Section~\ref{examples} proves sharpness, determines which odd
cycles occur as retracts and gives a finite procedure over number
fields. There is also a finiteness assertion over
\emph{every} field. Some finite induced subgraph $H$ satisfies
$\min(3,\cc(H))=\min(3,\cc(q))$ (Theorem~\ref{witness}).
Compactness alone would only give finite obstructions for
each smaller parameter separately.

\subsection{Windings}
Put $\alpha=1-2/r$. On a directed edge take the unique representative
$t$ of the colour difference in $[(1-\alpha)/2,(1+\alpha)/2]$ and
call $1-2t$ its increment. Reversing an edge negates its increment.
For a closed walk $R$ of length $k$, write $W(R)$ for the sum of
its increments. Since the sum of the $t$'s is integral, this
normalization of winding gives
\begin{equation}\label{wind}
 W(R)\in k+2\Z,\qquad |W(R)|\le k\alpha.
\end{equation}
For $r<4$ every four-step walk returning to its start has winding
zero. The two paths round a parallelogram therefore have equal
increment sums. In particular, interchanging adjacent steps of a
walk preserves the sum. Moving a single step past a closed walk
gives translation invariance within the component. We work on $A$
and call a finite list of steps with sum zero a \emph{relation}.
Thus $W$ is a function of relations. Steps may repeat.

\begin{thm}[Winding decomposition]\label{decomp}
Let $G(q)$ be nonbipartite, $\chr K\ne2$ and $0\le\alpha\le1/3$.
Consider circular $2/(1-\alpha)$-colourings of $A$ with zero
winding on every six-step relation. This last condition is
automatic for $\alpha<1/3$. The possible windings are exactly
\begin{equation}\label{formula}
 W(R)=\sum_i\frac{d_i}{p_i}\sum_{u\in R}\eps_i(u),
 \qquad \sum_i\frac{|d_i|}{p_i}\le\alpha,\qquad
 \sum_i d_i\ \text{odd}.
\end{equation}
Here $i$ runs over all reductions at primes $p_i\ge5$, with signs
normalized at the same $e$. In the exceptional case use instead
the two sign functions given on steps by the functionals of
Theorem~\ref{main}, with $p_i=5$. The integers $d_i$ have finite support and are unique for a given
winding. Every such winding is realized by a homomorphism $A\to\T$.
\end{thm}

When $2<\cc(q)<3$, the bound in \eqref{formula} leaves just one
term at the optimum.
For each edge we construct a closed walk of length $2p$ containing
that edge on which the bound in \eqref{wind} is attained. This
forces the increment on the edge, even when the graph has no
$p$-cycle. It is this last step that recovers the original colouring
from its winding.

\subsection{Context and method}
Vince introduced the star chromatic number \cite{Vince}, now called
the circular chromatic number. See Zhu \cite{Zhu} for the equivalent
formulations and basic theory. The graphs considered here are
representation graphs in the terminology of Lorenz and Zimmermann
\cite{LZ1,LZ2}, who study cliques, diameter and girth.
For the classical background on metric colourings and algebraic
planes see Woodall \cite{Woodall}, Johnson \cite{Johnson}, Fischer
\cite{Fischer,FischerC} and Benda and Perles \cite{BP}. Madore
\cite[Section 3]{Madore} uses valuations to specialize unit graphs.
Bardestani and Mallahi-Karai \cite[Theorem 1.1]{BMK} relate local
anisotropy and Borel chromatic number. Our inverse problem starts
with an arbitrary circle map and recovers a place with a prescribed
transverse condition.

Winding arguments occur in circular recolouring \cite{BMMN,BrewsterMoore}
and in gap theorems \cite{NPW}. On abelian Cayley graphs, Krebs and
Sankar \cite{KS} and Enami and Matsushita \cite[Theorem 1.3]{EM}
give exponent obstructions as the connection set varies.
Davidson \cite[Theorem 3.3]{Davidson} obtains the same prime ratios
for monomial steps generated by a root of unity, using the least odd
prime dividing its order. Here the connection set is the
\emph{whole} quadratic sphere, and the largest prime admitting a
reduction governs the answer.

Two public research projects give close antecedents.
Gal\'an \cite[Theorem 1 and Section 7]{GalanW} proves a character
criterion for homomorphisms to circular cliques of ratio below four
on abelian Cayley graphs, and finite attainment for finite connection
sets at rational optima strictly between two and four.
Our passage from windings to bounded additive representatives is
a version of that argument. See also his use of permutations of
tight steps \cite[F10]{GalanF}. The \texttt{kooshi} project
\cite{Kooshi} gives a character criterion at three and studies
the individual characters for the standard plane over real number
fields (FS91-J09-J4). For ordinary three-colourings of lattice
Cayley graphs, the same project studies the constraints on slopes
imposed by tight relations \cite[T21--T24]{KooshiF}.

For $x^2+y^2$ over number fields, Gal\'an
\cite[Theorems C, E and F]{Galan3} gives the possibilities
$2,3,7/2$ below four. In that setting orthogonal unit vectors
preclude \eqref{gram}. Adjoining $\sqrt d$ to reduce
$x^2+d y^2$ to a sum of two squares changes the set of steps.
The results here recover and separate reductions for general forms,
compute the entire winding by \eqref{formula}, and force the
individual optimal maps.

We outline the proof. In Section~\ref{symmetry} two six-step
identities make squares of certain linear isometries act trivially on
windings in the anisotropic case.
In characteristic zero it takes a separate argument to lift this
symmetry from relations to steps without enlarging the bound.
Section~\ref{liftsec} uses small rational rotations and commuting
averages to do so. In Section~\ref{gramsec} one odd relation forces
the resulting additive map to have bounded odd order. The Gram ring
acts on its translates, and the field quotients of that action give
the desired reductions. Finally Section~\ref{sepsec} separates
their signs, proves finiteness of the support and uses the short arc
of allowed increments to recover a real linear combination.
\par

\section{From walks to symmetric step functions}\label{symmetry}

First suppose $\chr K=2$ and $r<4$. Interchange adjacent steps to
reorder two copies of any relation into pairs of equal steps.
Each pair is a backtrack, so $2W=0$. By parity the graph is
bipartite. This proves the characteristic two assertion of
Theorem~\ref{main}.

We now assume the hypotheses of Theorem~\ref{decomp}. In characteristic
three a single step repeated three times has odd winding, so going
twice around this triangle contradicts the six-step hypothesis.
There are no reductions at $p\ge5$ in this characteristic either.
Henceforth the characteristic is zero or at least five.

We seek an odd real function $f$ on $U$, bounded in absolute value by
$\alpha$, such that
\begin{equation}\label{lift}
 W(R)=\sum_{u\in R}f(u),\qquad f(X^2u)=f(u)
\end{equation}
for every $X$ in the group $\mathcal G$ of bijective $K$-linear
isometries for which $X-\id$ has finite rank. We seek this symmetry
in the anisotropic case. Split planes will be dealt with separately.
In particular $\mathcal G$ contains the
orthogonal reflections
\[
 H_z x=x-2B(z,x)z/q(z),\qquad q(z)\ne0.
\]
It acts transitively on $U$. At least one of $q(u-v)$ and $q(u+v)$
is nonzero, so $H_{u-v}$ or $H_v H_{u+v}$ takes $u$ to $v$.

\subsection{Bounded representatives and the radical}
The following elementary averaging lemma will be useful several times.
\begin{lem}\label{fixed}
Let $\mathcal K$ be a nonempty closed convex subset of a product
$[-M,M]^I$. A commuting family of continuous affine self-maps of
$\mathcal K$ has a common fixed point.
\end{lem}
\begin{proof}
For one map $T$, average $h,Th,\ldots,T^{n-1}h$ for some
$h\in\mathcal K$. The image of the average differs from it by
at most $2M/n$ in each coordinate. By compactness the closed sets
of points meeting these decreasing error bounds have nonempty
intersection. The fixed set is again closed and convex and is
preserved by every other map. Induction handles finite families,
and compactness gives the assertion.
\end{proof}

In $[-\alpha,\alpha]^{A\times U}$ take all arrays whose sum along
every closed walk, at every starting vertex, equals the prescribed
winding. This is a closed convex set containing the original increments.
Translations of the starting vertex preserve it by translation
invariance of winding. Applying Lemma~\ref{fixed} gives a representative
$a(u)$ independent of the vertex, odd by backtracking, with
$|a|\le\alpha$ and $\sum_{u\in R}a(u)=W(R)$ for every relation.

In characteristic $p>0$, repeating a step $p$ times shows that
$pa(u)$ is an odd integer. Its residue modulo $p$ extends additively
to $A$ since it sums to zero modulo $p$ on relations.

For $z$ in the radical of $B$ we have
$a(u+z)+a(u-z)=2a(u)$ by the four-step condition. Boundedness
along $u+\Z z$ gives $a(u+z)=a(u)$. Thus we can work in the
nondegenerate quotient. Every nonempty relation there lifts by
adjusting the last step by a radical vector. Its winding, computed
using $a$, is independent of the lifts, so \eqref{wind} and the
short-relation conditions descend. The Gram ring and the set of
values on $e^\perp$ are unchanged. Every linear isometry preserves
the radical, and passage to the quotient preserves the finite-rank
condition. Thus a symmetric representative pulls back to one on
the original space. In the rigidity argument we will test the
original edge increments directly.

\subsection{Squares from two identities}
For a fixed relation $R$, let $s(X)=W(XR)$ on $\mathcal G$. It is a
bounded integer function. Write an isometry also for the shift
$s(X)\mapsto s(XT)$ when the isometry is $T$. If two sums of three
isometries agree on $V$, the corresponding sums of shifts agree on
$s$. Indeed apply the identity to each step separately after left
multiplication by $X$, and use $a$ and the six-step condition.

\begin{lem}\label{squares}
Let $T\in\mathcal G$ with $2\id\pm T$ invertible. If
\[
 P=(\id+2T)(2\id+T)^{-1},\qquad
 L=(2T-\id)(2\id-T)^{-1}
\]
both belong to $\mathcal G$, then $s(XT^2)=s(X)$ for all
$X\in\mathcal G$.
\end{lem}
\begin{proof}
The maps commute with one another and $T$. The identities
$2P+TP=\id+2T$ and $2L+\id=2T+TL$ hold on vectors. Thus
on shifts $(2+T)(1-P)s=(1-T)s$ and $(2-T)(1+L)s=(1+T)s$.
Multiplying gives
\[
 (4-T^2)Ds=(1-T^2)s,\qquad D=(1-P)(1+L).
\]
Shifts preserve the supremum norm, so applying $D^j$ gives
$3\norm{D^{j+1}s}_\infty\le2\norm{D^j s}_\infty$ by the reverse
triangle inequality.
Integrality implies $D^j s=0$ for large $j$, hence
$(1-T^2)^j s=0$. Descend through the differences, since a bounded
function with invariant first difference along an orbit is constant
on that orbit.
\end{proof}

For anisotropic $q$ the lemma applies to every $T\in\mathcal G$.
A kernel vector for $2\id\pm T$ would satisfy $q(x)=4q(x)$
and hence vanish. These maps are surjective since each differs
from a nonzero scalar by a map of finite rank. Indeed it suffices
to check surjectivity on the image of the perturbation and on the
quotient by that image. The fractions are isometries, since in
each fraction the numerator and denominator pull $q$ back to the
same form by expansion. Subtracting $\id$ gives a map of finite
rank in each case.
Consequently all translates of $W$ are acted on by commuting
involutions. Indeed the subgroup generated by squares is normal and
its quotient has exponent two, hence is abelian. In positive
characteristic the repeated-step formula now gives \eqref{lift}
with $f=a$.

\subsection{Split planes}\label{split}
If the nondegenerate space is isotropic, it contains a plane with
form $xy$. Take a nonzero isotropic $v$, choose $w$ with $2B(v,w)=1$
and replace $w$ by $w-q(w)v$. In characteristic zero Davies's theorem
\cite[Theorem 3]{Davies} even gives infinite chromatic number by
restricting to the rational split plane, as observed by Gal\'an
\cite{GalanP}. The following argument treats characteristic zero and every
characteristic at least eleven together. Put $z=(1,1)$
in this plane and let $T_t$ scale the coordinates by $t,t^{-1}$,
fixing its orthogonal complement. Such a scaling is a product of
two reflections (use normals $(t,1),(1,1)$). For $t=3,4$ the two
fractions in Lemma~\ref{squares} are again scalings, with nonzero
denominators (the factors to check are $t\pm2$ and $2t\pm1$).
For $n=9,16$ the relation
\[
 n(T_nz+T_n^{-1}z)-(n^2+1)z=0
\]
therefore has constant winding under powers of $T_n$. Here and below
positive integral coefficients denote repetitions and minus signs
reverse steps. The bounded sequence $b_j=a(T_n^j z)$ satisfies
$n(b_{j+1}+b_{j-1})-(n^2+1)b_j=c$ for a fixed integer $c$.
Subtract the constant solution and take suprema, using $2n<n^2+1$.
Thus both $64a(z)$ and $225a(z)$ are integral, forcing $a(z)=0$.
The relation for $16$ has odd length, a contradiction.

In characteristic seven the steps $(1,1),(2,4),(4,2)$ give a
triangle. In characteristic five the additive residue $5a\bmod5$
takes values $\pm1$ on the steps. Extend it to an $\F_5$-linear
functional on $V$ and write its restrictions to the two axes as
$C,D:K\to\F_5$. At $t$ and $2t$ the values $C(t)+D(1/t)$ and $2C(t)-2D(1/t)$
must both be signs. If $C(t)=0$ then the second is $-2$ times the first, impossible.
Thus $C$ is injective and $K=\F_5$.

A perpendicular vector of nonzero norm can now be rescaled to a
vector $w$ of norm one or two. In the first case $w,w\pm(1,0)$
are units. Their three images are distinct since $C(1)\ne0$,
but all are signs. In the second case $w\pm2z$ are units, where
$z=(1,1)$. The difference of their images is a sign, whereas
the difference of two signs belongs to $\{0,\pm2\}$. Both cases
are impossible. Thus the nondegenerate quotient is just this plane.

Its steps are $z,(2,-2)$ and their negatives. The two basis steps
are orthogonal, ruling out \eqref{gram}. Normalizing to value one on
$z$ leaves the two functionals $2x-y,2y-x$ for the residue $5a$.
This proves \eqref{formula} here. Indeed $5\alpha<2$, so there can
be only one coefficient, equal to $\pm1$, and each choice integrates
modulo one as in the general converse below. The original graph is
connected, since the two steps span the quotient additively and
every radical vector is a difference of two steps.

\section{A symmetric lift in characteristic zero}\label{liftsec}

Suppose $q$ is anisotropic in characteristic zero. Write $\D$ for
the rational vector space on symbols $[u]$, $u\in U$, subject to
$[-u]=-[u]$. Let $\pi:\D\to V$ be evaluation. We identify odd
real functions on $U$ with rational-linear maps on $\D$ and write
$W=a|_{\ker\pi}$. Clearing denominators shows that $W$ is determined
by the windings. Isometries act on both formal steps and actual
vectors, with $\pi$ intertwining the actions. We must first show that
$H_e$ acts as negation on $W$.

\begin{lem}[Cancellation]\label{cancel}
Let $b$ be a bounded odd function on $U$ with $bH_e=b$.
If $v=b|_{\ker\pi}$ is invariant under every unit reflection $H_u$,
then $v=0$.
\end{lem}

\begin{proof}
Fix $M$ with $|b|\le M$. On $E=\pi\D$ use the seminorm
\[
 \norm{x}=\inf\left\{\sum_j |a_j| : x=\sum_j a_j u_j,\quad
                         a_j\in\Q,\ u_j\in U\right\}.
\]
An odd function bounded by $C$ and vanishing on relations induces
a rational-linear functional on $E$ bounded by $C\norm{x}$, by
clearing denominators. The same convention applies within a subspace,
using only its own unit steps. We need no topology on $K$.

\smallskip\noindent\emph{On a plane.}
For $u\in U$ write
\[
 D_u=\ang{e,u}_K,\qquad J_u y=B(e,y)u-B(u,y)e .
\]
The rotations $H_w H_e$ for $w\in U\cap D_u$ commute. Indeed
\[
 H_wH_e=\id+2B(e,w)J_w+2J_w^2,
\]
by expansion, and each $J_w$ is a scalar multiple of $J_u$.
By Lemma~\ref{fixed} these rotations have a common fixed point $h$
on the compact convex set of odd functions bounded by $M$ and
agreeing with $v$ on relations. They act by precomposition, and
the set contains $b$. For every such $w$,
\[
 h(H_e w)=h(H_w H_e H_e w)=h(-w)=-h(w).
\]
Thus on a relation in $D_u$, reflection in $e$ both preserves $v$
and changes its sign. Consequently $b$ induces a functional $L_u$
of bound $M$ on the rational span of these plane steps. This also
covers $u=\pm e$.

\smallskip\noindent\emph{Small displacements.}
For $X$ preserving $v$ define $c_X:E\to\R$ by $c_X\pi=bX-b$.
Then $\abs{c_X(x)}\le2M\norm{x}$ and $c_{XY}=c_X Y+c_Y$.
In fact
\begin{equation}\label{small}
 |c_X(x)|\le2M\norm{Xx-x}.
\end{equation}
Indeed
\[
 c_{X^{j+1}}(x)-c_{X^j}(x)=c_X(x)+c_{X^j}(Xx-x).
\]
Sum over $0\le j<N$ and divide by $N$. The left side tends to zero,
and every error term on the right is bounded by $2M\norm{Xx-x}$.

\smallskip\noindent\emph{Reading a step by a rotation.}
The involution $S$ interchanging $e,u$ given by $H_{e-u}$, or
the identity if $e=u$, preserves $D_u$. The identity
$2J_u=S(H_u-H_e)$ gives $\norm{J_u y}\le\norm y$ both globally
and in $D_u$, since both summands are isometries.
For positive rational $t$ put
\[
 R_u=(\id+tJ_u)(\id-tJ_u)^{-1},\qquad T_u=R_u^2 .
\]
The denominator is invertible by anisotropy and $B(J_u y,y)=0$,
using finite rank as before. The same holds for the numerator,
which pulls $q$ back to the same form. Thus $R_u\in\mathcal G$ and
$R_u$ preserves $D_u$. Since $H_e J_u H_e=-J_u$,
$T_u=H_{R_u e}H_e$ preserves $v$.

In either seminorm, writing bounds on operators in the sense of
inequalities on all vectors, $R_u-\id=tJ_u(\id+R_u)$ gives
\[
 \norm{R_u-\id}\le2t,\qquad \norm{T_u-\id}\le4t,\qquad
 \norm{T_u-\id-4tJ_u}\le8t^2 .
\]
For the last bound use
$T_u-\id-4tJ_u=tJ_u(R_u-\id)(R_u+3\id)$.
Now $2J_u e=u+H_e u$, so $L_u(J_u e)=b(u)$ by $bH_e=b$.
Using the plane estimate gives
\begin{equation}\label{readout}
 \abs{c_{T_u}(e)-4t b(u)}
 =\abs{L_u((T_u-\id-4tJ_u)e)}\le8Mt^2 .
\end{equation}

\smallskip\noindent\emph{Cancellation.}
For a relation $\sum_{i=1}^k u_i=0$ set $T_i=T_{u_i}$,
$X=T_1\cdots T_k$ and $Y_i=T_{i+1}\cdots T_k$.
Then $\norm{Y_i-\id}\le4(k-i)t$. Since $\sum_i J_{u_i}=0$,
expanding $X-\id=\sum_i(T_i-\id)Y_i$ gives
\[
 \norm{X-\id}\le\sum_i(8+16(k-i))t^2=8k^2 t^2 .
\]
By \eqref{small}, $\abs{c_X(e)}\le16Mk^2t^2$ and
$\abs{c_{T_i}(x)}\le8Mt\norm x$. Hence by \eqref{readout},
\[
 \left|c_X(e)-4t\sum_i b(u_i)\right|
 \le\sum_i\left(8Mt^2+8Mt\norm{(Y_i-\id)e}\right)
 \le16Mk^2t^2 ,
\]
using $c_X=\sum_i c_{T_i}Y_i$. Divide by $4t$ and let $t=1/n$
tend to zero. This proves $\sum_i b(u_i)=0$ for every relation.
\end{proof}

\begin{prop}\label{boundedlift}
There is a representative satisfying \eqref{lift} with $|f|\le\alpha$.
\end{prop}
\begin{proof}
Unit reflections are conjugate, hence have the same action on the
translates of $W$ by Lemma~\ref{squares}. Apply Lemma~\ref{cancel} to
$(a+aH_e)/2$. Indeed its restriction to $\ker\pi$ is invariant under $H_e$ and
hence under all unit reflections. It follows that $WH_u=-W$ for every
unit $u$, and the same holds on all translates.

Write $P=(\id-H_e)/2$ on formal steps. It induces projection onto
$Ke$ on actual vectors. Replace $a$ by $aP$. On bounded functionals
$h$ with $hP=h$ vanishing on four-step relations, use the contractions
\[
 C_X h=hXP,\qquad X\in\mathcal G.
\]
They preserve these conditions since isometries carry four-step
relations to four-step relations. Moreover $C_X$ depends only on
$r_X=B(Xe,e)$. First, $h(u)=h(v)$ whenever $B(u,e)=B(v,e)$,
by the four-step relation $2P([u]-[v])$. Thus $hZ=h$ for $Z$
fixing $e$. If $r_X=r_Y$, choose such a $Z$ with $ZXe=Ye$ by
reflecting in the difference if necessary. Then
$2(ZXP-YP)[u]$ is a four-step relation, proving the assertion.

The contractions commute. Choose involutions $X,Y$ realizing the two
given images of $e$ (identity is allowed). We have
\[
 C_Y C_X h=(C_{XY}h-C_{XH_eY}h)/2 .
\]
Both subscripts on the right retain their $r$-values upon exchanging
$X,Y$, by taking adjoints. Now if $h$ represents $W$, then $C_X h$
represents $WX$, by oddness under $H_e$ on translates. Thus the
$C_X^2$ preserve the compact convex set of such representatives
bounded by $\alpha$ and satisfying $hP=h$. Compactness is pointwise,
as all conditions are closed in $[-\alpha,\alpha]^U$. Each map is continuous and affine in these coordinates.
Lemma~\ref{fixed} therefore gives a common fixed point $f$.

For an involution $X$ taking $e$ to $u$, put $P_u=(\id-H_u)/2$.
Then $f=fP_u P$. Expanding and using $fH_e=-f$ yields
$2f=fH_eH_u+fH_uH_e$. Along an $H_eH_u$-orbit this is a bounded
arithmetic progression. Hence $fH_u=-f$. Conjugation now gives
$fYP=fY$ for all $Y$, so $f=C_Y^2 f=fY^2$ as required.
\end{proof}

\section{The Gram ring acts on the lift}\label{gramsec}

Continue in the anisotropic case in either characteristic. Put
\[
 F(X)=f(Xe),\qquad g(X)=\tfrac12(1-F(X))\pmod1 .
\]
Assign $g(X)$ to the step $Xe$ and sum along paths from zero.
Equations \eqref{wind} and \eqref{lift} make this an additive
circle map $\theta:A\to\T$. Both $F$ and $g$ factor through the
quotient of $\mathcal G$ by its subgroup generated by squares, by
\eqref{lift}. Thus right shifts $[T]h(X)=h(XT)$ commute and
square to one on their translates. In particular
$([T]g)(X)=g(TX)=\theta(TXe)$.

\begin{lem}\label{torsion}
There is an odd integer $M$ with $Mg=0$. Let $N$ be the additive
group generated by the translates $[T]g$. The subring $\A$ of
$\operatorname{End}(N)$ generated by the shifts is a quotient of
$S$ via
\begin{equation}\label{trace}
 B(Te,e)\longmapsto [T].
\end{equation}
\end{lem}
\begin{proof}
Take an odd relation $T_1e+\cdots+T_ke=0$ and set $L=\sum_j[T_j]$.
Then $Lg=0$. Here is a division-free induction. If a sum $L'$ of $l$ commuting
involutions satisfies $(a+L')h=0$ for an integer $a$ with $a+l$
odd, then some odd multiple of $h$ vanishes. This is clear for
$l=0$. Write $L'=T+L''$. Then $(a+1+L'')(1+T)h=0$, so by induction
$m(1+T)h=0$ for some odd $m$. Thus $T(mh)=-mh$ and
$(a-1+L'')(mh)=0$. A second application of induction finishes the
proof. Apply this with $a=0$ to $g$ and take $M$ positive.
In particular multiplication by two is invertible on the group
of translates. The group is nonzero since $|F|\le1/3$.

For $r_T=B(Te,e)$ and any $X$ we have
$2r_T Xe=XTe-XH_eTe$. Thus $2r_T$ preserves $A$, and
\[
 \theta(2r_T Xe)=g(XT)-g(XH_eT)=2g(XT)
\]
by commutation and $g(XH_e)=-g(X)$. The same identity holds for
every translate, with $\theta$ precomposed by an isometry. Thus
each $h\in N$ is of the form $h(X)=\theta_h(Xe)$ for a unique
additive $\theta_h$ on $A$, and $\theta_{2[T]h}(x)=\theta_h(2r_T x)$
for all $x\in A$. Iteration shows that an integral polynomial
relation among the $2r_T$ gives the same relation among the $2[T]$
on $N$. The inverse of two in $\A$ is an integer multiple of the
identity since $M$ is odd. This proves \eqref{trace}, since
transitivity gives every Gram entry as some $r_T$.
\end{proof}

We record the elementary valuation facts used below. A valuation
ring $\OO\subseteq K$ contains $s$ or $s^{-1}$ for every $s\ne0$.
Its nonunits form its maximal ideal $\m$, since of any two nonzero
elements one divides the other. We use additive values $\nu$ in the
ordered group $K^*/\OO^*$, with $\nu(x)\ge0$ for $x\in\OO$ and
$\nu(0)=\infty$.

\begin{lem}\label{dominate}
Every local subring $(R,\mathfrak n_R)$ of $K$ is dominated by
a valuation ring $(\OO,\m)$ of $K$, meaning that $R\subseteq\OO$
and $\m\cap R=\mathfrak n_R$.
\end{lem}
\begin{proof}
Take a maximal local overring under domination, using unions of chains.
Write it as $(D,\mathfrak n)$. For $x\notin D$ we must have
$\mathfrak nD[x]=D[x]$, or localization at a maximal ideal containing
that ideal contradicts maximality. Write $1=\sum_{j=0}^n a_j x^j$
with $a_j\in\mathfrak n$. Multiplying by $x^{-n}$ and dividing by
$1-a_0$ shows $x^{-1}$ integral over $D$. Hence $D[x^{-1}]$ is
finite as a $D$-module and $\mathfrak nD[x^{-1}]$ is proper. Indeed
otherwise a finite generating column would be fixed by a matrix over
$\mathfrak n$, whereas the identity minus that matrix has unit
determinant. The same localization argument gives $x^{-1}\in D$.
\end{proof}

\begin{lem}\label{valuation}
Let $\chr K\notin\{2,3\}$ and let $p$ be any odd prime. For any
quadratic space with a unit, a reduction \eqref{gram} gives a valuation ring
of residue characteristic $p$ inducing that reduction and satisfying
\begin{equation}\label{avoid}
 q(y)\notin\OO^*\qquad(y\perp e).
\end{equation}
Conversely each such ring gives a reduction.
\end{lem}
\begin{proof}
Dominate the localization of $S$ at $\ker\rho$. For $y\perp e$
put $d=q(y)$. If $1+d\ne0$, the step
\begin{equation}\label{stereo}
 u(y)=\frac{(1-d)e+2y}{1+d}
\end{equation}
has trace $x=(1-d)/(1+d)$ reducing to a sign. If $d$ were a
unit, reducing $(1+d)x=1-d$ would contradict odd residue
characteristic for either sign. If $d=-1$, replace $y$ by $2y$. Its norm $-4$ is a unit different
from $-1$ since the residue characteristic is odd and $\chr K\ne3$.

Conversely write a step as $xe+y$ with $y\perp e$. If $x$ is
outside $\OO$, then $q(y/x)=x^{-2}-1$ is a unit. Hence $x\in\OO$,
and $1-x^2=q(y)$ lies in $\m$. Transitivity shows that every Gram
entry is integral and reduces to a sign, so the image of $S$ lies
in the prime field. For unit $u,v$ let
$a,b,c$ be the residues of $B(e,u), B(e,v), B(u,v)$, respectively.
The trace of $H_vu$ also reduces to a sign, so
$0=(a-2bc)^2-a^2=4bc(bc-a)$. Thus $c=ab$.
\end{proof}

In particular a reduction in the cases at issue forces anisotropy
after removing the radical. Indeed a split plane represents $-1$
perpendicularly to a suitable unit, and transitivity transfers this
to $e$. For a reduction write $\chi(X)=\eps(Xe)$. Invariance of
the Gram matrix in \eqref{gram} gives
\begin{equation}\label{char}
 \eps(Xu)=\chi(X)\eps(u).
\end{equation}
Thus $\chi$ is a sign character. In \eqref{stereo} the sign of
$u(y)$ is positive if $\nu(d)>0$ and negative if $\nu(d)<0$.

\subsection{A walk testing a prime}\label{testsec}
We need a relation whose signs are all positive for a given reduction,
including temporarily $p=3$. In characteristic $p$ simply take $p$
copies of $e$ twice. In characteristic zero a valuation can have
arbitrary rank, so rescaling an arbitrary transverse vector by powers
of $p$ need not change the sign of its value.

\begin{lem}\label{test}
Suppose $\chr K=0$ and $G(q)$ is nonbipartite. Each reduction at
an odd prime $p$ admits a $2p$-step relation through $e$ with all
signs positive. More precisely, it has the form
\begin{equation}\label{walk}
 a e-bu-az+bw=0,\qquad
 a=(p+1)/2,\quad b=(p-1)/2,
\end{equation}
with $\eps(u)=\eps(z)=-1$ and $\eps(w)=1$.
\end{lem}
\begin{proof}
Use the valuation of Lemma~\ref{valuation}. On an odd relation
write $u_j=x_j e+z_j$ with $z_j\perp e$. Then
$N=\sum_j\eps(u_j)$ is a nonzero integer divisible by $p$ and
$\sum_j x_j=0$. Some index has
\[
 0<\nu(q(z_j))=\nu(x_j-\eps(u_j))\le\nu(N)
     =\operatorname{ord}_p(N)\nu(p),
\]
since $x_j+\eps(u_j)$ is a unit. Dividing $z_j$ successively by $p$
must therefore give a $y$ with $\nu(q(y))<0<\nu(q(py))$, since
equality to zero is excluded by \eqref{avoid}.

Take $u=u(y)$ and $w=u(-py)$ as in \eqref{stereo}, with signs
$-1$ and $1$, respectively. Write $d=q(y)$.
The chord $h=u-w$ satisfies
\[
 q(h)=\frac{4d(p+1)^2}{(1+d)(1+p^2d)},\qquad
 B(e,h)=\frac{2d(p^2-1)}{(1+d)(1+p^2d)} .
\]
Consequently $z=e-(b/a)h$ is the reflection $H_he$, in particular
a unit. This gives \eqref{walk}, and reducing the trace of this
identity gives $\eps(z)=-1$ since $b\equiv-a\bmod p$.
\end{proof}

The sign function determines its prime, since a second prime must
divide the sign sum $2p$ of this test. In positive characteristic
the ground characteristic already determines it.

Let $\Omega$ be the set of maximal ideals of $\A$. Every residue
field is a prime field of odd characteristic dividing $M$, since
the shifts become signs and generate $\A$. By \eqref{trace} the
residue maps give reductions. Indeed for $u=Xe,v=Ye$ the image
of $B(u,v)=r_{X^{-1}Y}$ is the product of the images of $[X]$
and $[Y]$.
Different maximal ideals give different signs, by the prime
uniqueness just proved. We identify the ideals with the characters
$\chi$ so obtained.

\begin{lem}\label{three}
No member of $\Omega$ has residue characteristic three.
\end{lem}
\begin{proof}
Only characteristic zero needs consideration. A
reduction at three would give \eqref{walk} with $a=2,b=1$.
Choose isometries $T,D,L$ sending $e$ to $u,z,w$, respectively.
Every translate has six steps and winding zero, so
\[
 2(1-[D])F=([T]-[L])F .
\]
Put $E=(1-[D])F$. Applying $1-[D]$ once more gives
$4E=([T]-[L])E$ since shifts commute and square to one.
Taking suprema shows $E=0$. Thus $[D]g=g$, so $[D]=1$ in $\A$,
contradicting $\chi(D)=-1$ for that member.
\end{proof}

\section{Separating the reductions}\label{sepsec}

Call a subset of sign characters specified by finitely many conditions
$\chi(X_j)=\tau_j$ a cell. We first work with any family of reductions
of the same nonbipartite space, still in characteristic zero or at
least five. We require no independence of the inducing valuations.

\begin{lem}\label{separation}
For every nonempty cell $C$ there are finitely many isometries
$Y_j$ with positive sign everywhere outside $C$ and with at least one
negative sign at each point of $C$.
\end{lem}
\begin{proof}
For the whole family use $H_e$. Otherwise put $r_j=B(X_je,e)$,
$z_j=X_je-r_j e$ and
\[
 c=1-\prod_j\frac{1+\tau_j r_j}{2}.
\]
Thus $c$ reduces to zero on $C$ and one off $C$, so $c\ne0$.
Every $d_j=q(z_j)=1-r_j^2$ reduces to zero everywhere. Some $d_j$ is
nonzero since otherwise all $r_j$ are $\pm1$ and all tests constant.
For $d_j\ne0$ take $Y_j=H_{ce+z_j}H_e$, which sends $e$ to
$u(z_j/c)$ of \eqref{stereo}. Off $C$, the value of $d_j/c^2$
is positive, giving the positive sign.

At a member of $C$ choose $j$ minimizing $\nu(d_j)$. Each
$1-\tau_i r_i$ has value at least $\nu(d_j)$ because $1+\tau_i r_i$
is a unit. Expanding the product gives $\nu(c)\ge\nu(d_j)>0$.
Now $\nu(d_j/c^2)<0$, as required.
\end{proof}

In particular on a finite family every sign pattern occurs, by
isolating singletons and multiplying the resulting isometries.

\begin{lem}\label{finiteness}
The set $\Omega$ is finite.
\end{lem}
\begin{proof}
A cell $C$ determines an idempotent
$P_C=\prod_j\bigl((1+\tau_j[X_j])/2\bigr)$ in $\A$. Any empty cell has zero
idempotent, since a nonzero idempotent survives in some field
quotient (take a maximal ideal containing its complement).
Thus identities of sign patterns for finitely many shifts may be
checked on their simultaneous sign cells by inserting the sum of
the orthogonal idempotents. We do not assume that $\A$ is reduced.

Call $Y$ supported on $C$ if $\chi(Y)=1$ off $C$. Then
$1-[Y]=P_C(1-[Y])$. For nonempty $C$ the ideal $P_C\A$ is
spanned additively by these differences. Indeed for the finitely
many $Y_j$ of Lemma~\ref{separation},
\[
 P_C=1-\prod_j\frac{1+[Y_j]}2
\]
by the sign-cell observation. Expand to express it as a combination
of differences for products of the $Y_j$ (division by two is
multiplication by an integer modulo $M$). To see closure under
multiplication by arbitrary shifts $[X]$, observe that
$[X](1-[Y])$ need not itself be a supported difference. Subdivide
$C$ by the sign of $X$ instead. On each subcell $[X]$ acts by its
specified sign, and its idempotent has the same expansion by supported
differences. This proves the spanning assertion since shifts span $\A$.

For each nonempty $C$ some supported $Y$ has $g(Y)\ne g(\id)$.
Otherwise $L\mapsto (Lg)(\id)$ would kill $P_C\A$, hence
$(P_Cg)(X)=0$ for every $X$. This forces $P_C=0$ by cyclicity,
a contradiction.

Take disjoint nonempty cells and such a $Y_i$ for each.
For $i\ne j$ we have $(1-[Y_i])(1-[Y_j])=0$.
The mixed difference of $F$ is therefore an even integer, by the
definition of $g$. Its absolute value is at most $4\alpha<2$, so it
vanishes. Hence on products over arbitrary subsets the changes
$F(Y_i)-F(\id)$ add as real numbers. Their absolute values sum to
at most $2\alpha$ by comparing the subsets of positive and negative
changes. Each is a nonzero multiple of $2/M$ since $Mg=0$.
Thus at most $M\alpha$
disjoint nonempty cells exist. Finitely many distinct characters can
always be separated by finitely many tests, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{decomp}]
List $\Omega=\{\chi_1,\ldots,\chi_s\}$. The singleton idempotents
sum to one and $[X]$ acts on the $i$th by $\chi_i(X)$. Thus the
signs determine $g(X)$ and hence $F(X)$, since the allowed real
interval has length less than two. All sign patterns occur. The
mixed difference argument in Lemma~\ref{finiteness}, applied at
every starting pattern to two single flips, shows that changing one
sign has an effect independent of the others. Starting at the
all-positive vertex gives an affine expression with zero constant
term by $F(XH_e)=-F(X)$. Write
\[
 F(X)=\sum_i b_i\chi_i(X),\qquad \sum_i |b_i|\le\alpha,
\]
where the inequality follows by choosing the maximizing pattern.

Fix $i$ and let $Y$ flip just that sign. Since $Mg=0$, comparing
$F(\id)$ and $F(Y)$ gives $Mb_i\in\Z$. Now take the $2p_i$-step
test with positive $i$th signs, using twice a repeated-step cycle
in positive characteristic. Applying $Y$ to its steps changes the
winding by $-4p_i b_i$. The change is even by \eqref{wind}, so
$2p_i b_i\in\Z$. Since $M$ is odd, $d_i=p_i b_i$ is integral.
Summation over $R$ proves \eqref{formula}. On an odd relation
each sign sum divided by its prime is odd, proving the parity assertion.

Conversely, given \eqref{formula}, set
$f(u)=\sum_i(d_i/p_i)\eps_i(u)$. On each relation the sum of $f$
is integral and has the parity of its length, since every sign sum
is divisible by the associated odd prime. Integrating
$(1-f(u))/2$ modulo one gives the desired additive colouring.
On a six-step relation each sign sum is even and divisible by
$p_i\ge5$, hence zero. This verifies the six-step condition also
at $\alpha=1/3$.
For uniqueness take the union of two proposed supports and an
odd relation $R$. For each $i$ choose $Y$ flipping only sign $i$
on that union. Then
\[
 W(R)-W(YR)=\frac{2d_i}{p_i}\sum_{u\in R}\eps_i(u).
\]
The sum is odd, so this determines $d_i$ including the case of zero.
In the exceptional plane a repeated basis step determines its own
increment, giving uniqueness directly. The preceding split-plane
analysis and Lemma~\ref{three} complete the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Use Lemma~\ref{valuation} and Theorem~\ref{decomp}. In characteristic
three there is a triangle and neither a reduction nor a valuation
ring of residue characteristic at least five. In the exception use
the two signs at five, normalized at $(1,1)$ in the quotient.
A colouring below three requires a nonzero coefficient, hence
$\alpha\ge1/p$ for the largest available prime $p$. A single
coefficient $1$ at that prime realizes equality. At equality exactly
one coefficient is nonzero and it is $\pm1$. Choose the positive
orientation.

Fix a unit $u$. In characteristic zero normalize the reduction at
$u$, giving the signs $v\mapsto\eps(u)\eps(v)$ by \eqref{gram}.
Apply Lemma~\ref{test} with $u$ in place of $e$. Its proof applies
in the original space, even with radical. In positive characteristic
take $2p$ copies of $u$, also in the exceptional case.
Thus we have a $2p$-step relation beginning with $u$ on which every
original sign is $\eps(u)$. Its winding is $2\eps(u)$, so every
increment equals $\eps(u)/p$ by equality in \eqref{wind}.
Translation invariance forces this at every starting vertex. Integrating
the increments gives \eqref{optimal}. The normalization distinguishes
the two orientations, and the step signs recover the reduction or
exceptional functional. Other components can be treated independently.
\end{proof}

\section{Finite witnesses and local computation}\label{examples}

Tight cycles give a classical test for optimality on finite graphs
\cite{Guichard}. Our use of compactness requires tight walks of
controlled length in an infinite graph.

\begin{thm}\label{witness}
There is a finite induced subgraph $H$ of $G(q)$ with
\[
 \min(3,\cc(H))=\min(3,\cc(G(q))).
\]
Suppose $\cc(G(q))=2p/(p-1)$ for a prime $p\ge3$ and fix an
optimal colouring. Call a cycle \emph{tight} if all increments are
$1/p$ in one orientation.
\begin{enumerate}
\item If there is a $p$-cycle, every edge lies on a tight induced
$p$-cycle.
\item Otherwise every vertex lies on a tight induced $2p$-cycle.
For $p\ge5$ this holds for every edge.
\end{enumerate}
The cycles obtained remain tight and induced under arbitrary
permutations of their steps.
\end{thm}
\begin{proof}
By parity in \eqref{wind}, the winding of every closed walk of
length $p$ is $\pm1$. Thus the walk is tight after choosing its
orientation. If there is one, there is one through any given edge
by transitivity of translations and linear isometries.
For $p\ge5$ we also have a tight $2p$-step walk through every edge
by the proof of Theorem~\ref{main}.

For $p=3$, take any starting vertex and work on its component.
Vanishing on all six-step relations would give \eqref{formula} by
Theorem~\ref{decomp}. A nonzero coefficient would then give a
colouring below three by Theorem~\ref{main}. Thus there is a
six-step walk with nonzero even winding, forcing equality on all
its steps.

To see that these walks give the asserted cycles, take a tight
$p$-step walk, or a tight $2p$-step walk if there is no closed walk
of length $p$. Tightness survives permutation by winding invariance.
The colours repeat with exact period $p$, since the step on the
circle is $(p-1)/(2p)$. A repeated vertex before the end would
require a gap of $p$ steps. This is impossible in the shorter walk
and is excluded by hypothesis in the longer one. Two colours among
these $p$ meet the distance bound only at cyclic separation
$(p-1)/(2p)$. Thus a chord can only join indices differing by
$\pm1$ modulo $p$. In the shorter walk these indices are consecutive.
In the longer walk any such chord closes an arc of length $p-1$
to form a forbidden closed walk of length $p$. This proves both assertions,
including the equivalence between a $p$-cycle and a closed walk of
length $p$ here.

For the finite witness a single edge suffices in the bipartite
case. Otherwise put $r=\min(3,\cc(G(q)))=2p/(p-1)$, with $p=3$
if $r=3$. Every circular $r$-colouring has a tight $2p$-step walk,
using a $p$-cycle twice if necessary. This statement is vacuous
when there is no such colouring.
In $\T^A$ impose the closed conditions of a circular $r$-colouring
on each edge. For each closed $2p$-step walk impose the
additional condition that its edges obey the bound and its winding
be zero. This is closed because the representative of a circle
difference is continuous away from zero. No point satisfies the
entire family, so a finite subfamily already fails. Take the induced
graph on the vertices involved. A colouring at a smaller parameter
would meet all these conditions by \eqref{wind}, since at length
$2p$ the absolute winding would then be less than two.
\end{proof}

\subsection{The prime two}
For the standard plane over a number field, see Gal\'an's dyadic
ramification criterion \cite{Galan2}. We give a criterion for the
bipartite alternative over arbitrary fields of characteristic
different from two. Write $D=q|_{e^\perp}$.

\begin{prop}\label{binary}
In characteristic different from two, $G(q)$ is bipartite if and only if there is
a valuation ring $\OO$ of residue characteristic two with
\[
 D(e^\perp)\cap(-1+4\OO)=\varnothing .
\]
\end{prop}
\begin{proof}
First we show that bipartiteness is equivalent to the existence of
a dyadic valuation with $2B(e,u)\in\m$ for every $u\in U$.
Given a bipartition, let $E\subset A$ be the subgroup of translations
of $A$ preserving its two colours. These are precisely the endpoints
of even walks from zero, since translation carries walks to walks. Set
\[
 T=\{a\in K:aA\subset A\},\qquad I=\{a\in T:aA\subset E\}.
\]
Then $I$ is a proper ideal of $T$. Every $t=2B(u,v)$ belongs to $I$.
Indeed, for any step $w$, carry $v$ to $w$ and $u$ to $z$ by an
isometry. Then $tw=z-H_w z$ is the difference of two steps, hence
belongs to $E$. Apply Lemma~\ref{dominate} at a maximal ideal of
$T$ containing $I$. In particular $2=2B(e,e)$ has positive valuation.
Conversely, all doubled pairings then lie in $\m$ by transitivity,
so expanding $q$ on an odd relation gives a contradiction.

For $x=B(u,e)\ne-1$
the parametrization \eqref{stereo} is exhaustive by taking
$y=(u-xe)/(1+x)$. Thus $2x=4/(1+D(y))-2$ lies in $\m$ precisely
when $1+D(y)\notin4\OO$. The trace $-1$ passes automatically.
If $D(y)=-1$, replace $y$ by $3y$ to get $1+D(3y)=-8\in4\OO$
with nonzero denominator. This proves the claim.
\end{proof}

\subsection{Number fields}
Let $K$ be a number field. Given a finite-rank form with a specified
unit $e$, remove the radical and write $q=x^2+D$ in orthogonal
coordinates starting with $e$. If $D$ has dimension zero the
steps project to $\pm1$ and the graph is bipartite. Otherwise
the following finite procedure computes $\min(3,\cc(q))$.

A valuation ring of positive residue characteristic contains the
ring of integers of $K$ by integrality, and dominates its localization
at the contracted prime. That localization is a discrete valuation
ring \cite[Chapter I, \S\S 3, 11]{Neukirch}. Its units remain units
and its uniformizer remains a nonunit, so the two rings coincide.

At each prime ideal under consideration normalize $\nu$ to have
group $\Z$, choose a uniformizer $\varpi$ and rescale the diagonal
coordinates so that
$D(Y)=\sum_j d_j Y_j^2$ has $\nu(d_j)\in\{0,1\}$.
Put $h=\nu(2)$. We give a single lifting argument for both local
tests. It works over the field itself, without taking a completion.

\begin{lem}\label{digits}
Let $b\in\OO$ and $m\ge1$. The form $D$ represents a value in
$b+\varpi^m\OO$ if and only if at least one of the following
congruences has an integral solution, where \emph{primitive} means
that some coordinate is a unit.
\begin{align}
 D(Y)&\equiv b\varpi^{2a}\pmod{\varpi^{2a+m}}
        &&(0\le a\le h),\label{dyadic1}\\
 D(Y)&\equiv0\pmod{\varpi^{2h+2}}
        &&(Y\ \text{primitive}).\label{dyadic2}
\end{align}
\end{lem}
\begin{proof}
Given a representing vector $y$, take the least $a\ge0$ making
$Y=\varpi^a y$ integral. This gives \eqref{dyadic1} or, for $a>h$,
\eqref{dyadic2}. Conversely divide by $\varpi^a$ in the first
case. In the second, put $z=b\varpi^{2h+2}$ and fix a unit coordinate
$Y_j$, with $s=\nu(d_j)$. Whenever $\nu(D(Y)-z)\ge l\ge 2h+2$,
add $(z-D(Y))/(2d_jY_j)$ to $Y_j$. This preserves the unit coordinate,
cancels the error to first order and leaves a quadratic error of
valuation at least $2l-2h-s>l$. After $m$ such corrections divide
the vector by $\varpi^{h+1}$. The resulting error has valuation at
least $m$.
\end{proof}

All the congruences are tests in finite quotient rings. At each
dyadic prime use $b=-1$, $m=2h$. If some such prime has
neither kind of solution, return two by Proposition~\ref{binary}.
Otherwise the graph is nonbipartite. Mark each prime above a rational
$p\ge5$ satisfying
\begin{equation}\label{oddtest}
 \nu(d_j)=1\text{ for every }j,\qquad
 \sum_j\overline{(d_j/\varpi)}Y_j^2
     \text{ is anisotropic over the residue field}.
\end{equation}
Indeed, at odd primes $h=0$. A coefficient of value zero represents
a unit. If all have value one, \eqref{dyadic1} is impossible for
any unit $b$ and $m=1$, while \eqref{dyadic2} is precisely isotropy
of the displayed residue form. Thus \eqref{oddtest} is equivalent to
\eqref{avoid}. Each marked prime lies in the support of every original
nonzero coefficient, leaving only finitely many primes to check.

Return three as the truncated answer if no prime is marked, and
$2p/(p-1)$ for the largest underlying marked $p$ otherwise.
Distinct marked primes $\mathfrak p,\mathfrak q$ above $p$ give
different signs. Start with $y\perp e$ of negative norm valuation
at $\mathfrak q$, as in Lemma~\ref{test}. Multiply $y$ by a high
power of an element of $\mathfrak p\setminus\mathfrak q$. The norm
now has positive valuation at $\mathfrak p$ and still negative
valuation at $\mathfrak q$, so \eqref{stereo} separates the signs.
Thus the number of optimal colourings up to circle isometry on one
component in the latter case is the number of marked primes over
that $p$.

In particular a nonbipartite example below three over an algebraic
extension of $\Q$ has rank at most three. Otherwise restrict the
valuation and three nonzero orthogonal transverse coefficients to
a number field. A ternary diagonal form with nonzero coefficients
over an odd finite field is isotropic. Fixing the third coordinate
to one reduces to intersecting two sets each of size $(|k|+1)/2$
in the residue field $k$. This contradicts \eqref{oddtest}.

\subsection{Examples and sharpness}
For positive squarefree $d$ over $\Q$ we obtain
\begin{equation}\label{rational}
 \cc(x^2+d y^2)=
 \begin{cases}
 2 & d\equiv1,2\pmod4,\\
 3 & d=3,\\
 2p/(p-1)&d\equiv3\pmod4,\ d>3,\quad p\text{ the largest prime dividing }d .
 \end{cases}
\end{equation}
The bipartite cases also follow by restriction of Johnson's
two-colouring \cite{Johnson} along $(x,y)\mapsto(x,\sqrt d\,y)$.
For a direct proof, a dyadic unit $dy^2$ requires $d$ odd and $y$ a unit,
so it is $-1$ modulo four precisely for $d\equiv3\pmod4$.
The odd-prime test marks exactly the prime divisors $\ge5$.
For $d=3$ there is a triangle with steps $(1,0),(-1/2,\pm1/2)$,
and reduction of the first coordinate modulo three colours it by
Lemma~\ref{valuation} and the same odd-prime test. Taking $d=p$
if $p\equiv3\pmod4$ and $d=3p$ otherwise proves Corollary~\ref{gap}.

We can now determine which odd cycles occur as retracts.
A retraction is a graph homomorphism onto a subgraph fixing
its vertices. For odd $n\ge3$ a retraction onto $C_n$ forces
$\cc(q)=\cc(C_n)=2n/(n-1)$. Indeed the maps in both directions
give equality, and the odd winding bound \eqref{wind} on $C_n$
is attained by advancing $(n-1)/(2n)$ at each step.
Corollary~\ref{gap} forces $n$ to be prime.

Conversely, every odd prime $p$ occurs. Put $b=1$ if
$p\equiv3\pmod4$ and $b=3$ otherwise. For $d=bp$ take
\[
 a=(p+b)/4,\qquad c=(p-b)/2,\qquad
 u_\pm=\frac1{2a}(-c,\pm1).
\]
Here $a,c$ are positive integers and $4a^2-c^2=d$. Thus
$a(u_++u_-)+c(1,0)=0$ is a relation of length $p$.
Reduction of the first coordinate on $A$ maps each of these
steps to $1$ and every unit to $\pm1$. The walk therefore maps
bijectively around $C_p$. Composing with its inverse on the walk
gives a retraction, extended as usual to the other components.

Away from the optimum several primes can contribute to a single
winding. Take $d=3\cdot7\cdot11\cdot13$. The three normalized
reductions at $7,11,13$ with coefficients one have total cost
$1/7+1/11+1/13<1/3$. Theorem~\ref{decomp} gives an additive
colouring whose winding uses all three primes.
The unconstrained optimum comes from $13$.

There can also be several optima. Consider $x^2+11y^2$ over
$\Q(\sqrt5)$. Its rational subgraph is nonbipartite by
\eqref{rational}. The polynomial $T^2-T-1$ of the integral generator
$(1+\sqrt5)/2$ has the distinct roots $4,8$ modulo $11$.
The two primes over $11$ are therefore unramified and are precisely
the marked primes. The optimum is $11/5$ with two choices up to
circle isometry on one component.

\subsection{At the endpoint}
The six-cycle conclusion of Theorem~\ref{witness} is nonvacuous even
for rational positive forms. Take
\[
 q=x^2+21y^2+39z^2 .
\]
The $x,z$ section is nonbipartite since $39\equiv3\pmod4$.
No prime $\ge5$ divides both transverse coefficients. At three,
$7y^2+13z^2$ is anisotropic in the residue field, so
\eqref{avoid} holds and the first coordinate modulo three gives a
three-colouring. Thus $\cc=3$. A triangle, moved to have an edge
from zero to $e=(1,0,0)$, would have third vertex with first
coordinate $1/2$, forcing $7Y^2+13Z^2=1$ over $\Q$ after doubling
the other coordinates. The summands have opposite valuation
parities at seven when nonzero, so both coordinates are integral
there. Reduction gives $-Z^2=1$ in $\F_7$, impossible.
For a tight six-cycle in the $z=0$ plane divide each of
\[
 (55,0),\ (55,0),\ (22,-11),\ (-41,8),\ (-41,8),\ (-50,-5)
\]
by $55$. The steps sum to zero and their first coordinates all
reduce to one modulo three.

The six-step hypothesis at $\alpha=1/3$ cannot simply be dropped.
On $x^2+y^2+3z^2$ over $\Q$, every step is integral at three.
Indeed the two summands $x^2+y^2$ and $3z^2$ have respectively
even and odd valuation when nonzero, since $-1$ is a nonsquare
modulo three. Exactly one of $x,y$ is nonzero modulo three.
On $A$ use the colour $(x+y)/3$, where $x+y$ is first reduced
modulo three. The triangle with steps $(1,0,0),(-1/2,0,\pm1/2)$
has winding one. Applying the square of $(x,y,z)\mapsto(-y,x,z)$
changes it to minus one. Thus even square invariance can fail.

\section*{Methodology and AI disclosure}
This paper develops the A-052 notes of the \emph{Six Chromatic
Plane} project. Project records identify GPT-6.3 Astra Persistent
as the AI system used to develop the classification, proof drafts
and examples. OpenAI Codex, based on GPT-6, generated the text and
contributed mathematical arguments, including the derivation of the
Gram action and the odd-order argument. It also searched the literature,
checked proofs and wrote and ran exact arithmetic and graph tests in Python.

Codex developed a Lean~4 formalization using Mathlib and earlier project code.
The formalization verifies the gap, winding decomposition, arithmetic
criteria, rigidity, finite witnesses and the classification of odd-cycle
retracts. Its statement guide records differences of proof and remaining
gaps, including individual examples. These checks do not establish priority.
Independent human review is pending.

\makeatletter\renewcommand{\@biblabel}[1]{#1.}\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}